\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}        
\usepackage{iftex}          
\ifPDFTeX                   
  \usepackage[activate={true,nocompatibility},final]{microtype}
\else                       
  \usepackage[protrusion=true,final]{microtype}
\fi

\usepackage[margin=1in]{geometry}

\usepackage{authblk}                    

\usepackage{amsmath}
\usepackage{amssymb,amsfonts}
\usepackage{mathtools}      
\usepackage{bm}             
\usepackage{nicefrac}
\allowdisplaybreaks         

\usepackage{amsthm}

\usepackage{graphicx}
\graphicspath{{figures/}{./}}                       
\usepackage{booktabs}                               
\usepackage{multirow,makecell,array}
\usepackage[font=small,labelfont=bf]{caption}       
\usepackage{subcaption}                             
\usepackage{algorithm}
\usepackage{algpseudocode}                          

\usepackage{enumitem}
\setlist[itemize]{leftmargin=2.2em,itemsep=2pt,topsep=2pt}
\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=2pt}

\usepackage{xcolor}
\definecolor{LinkColor}{rgb}{0.10,0.40,0.75}        
\definecolor{CiteColor}{rgb}{0.70,0.25,0.20}        
\definecolor{UrlColor} {rgb}{0.20,0.50,0.50}        
\definecolor{TodoColor}{rgb}{0.80,0.30,0.10}        

\usepackage{tikz}
\usetikzlibrary{positioning,calc,arrows.meta,decorations.pathreplacing}
\definecolor{PBlue}{HTML}{2166AC}\definecolor{PBlueT}{HTML}{1A5391}\definecolor{PBlueL}{HTML}{D8E5F2}
\definecolor{POrange}{HTML}{D6601A}\definecolor{POrangeT}{HTML}{B04A0C}\definecolor{POrangeL}{HTML}{F7DCC7}
\definecolor{PGrey}{HTML}{8C8C8C}\definecolor{PGreyT}{HTML}{6B6B6B}\definecolor{PGreyL}{HTML}{ECECEC}
\definecolor{PInk}{HTML}{262626}
\tikzset{
  ptitle/.style={font=\footnotesize, text=PInk, align=left, anchor=north west, inner sep=0pt},
  plabel/.style={font=\scriptsize, inner sep=1.5pt},
  pstep/.style={font=\footnotesize\bfseries, text=PInk},
  pthen/.style={font=\large, text=PGreyT},
}

\usepackage[round,sort&compress]{natbib}

\usepackage{url}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=LinkColor,
  citecolor=CiteColor,
  urlcolor=UrlColor,
  breaklinks=true,
  bookmarksnumbered=true,
}
\usepackage{bookmark}                               

\numberwithin{equation}{section}

\newif\ifdraft \draftfalse
\ifdraft
  \usepackage{lineno}\linenumbers
  \newcommand{\todo}[1]{\textcolor{TodoColor}{\textbf{[TODO:}~#1\textbf{]}}}
\else
  \newcommand{\todo}[1]{}                            
\fi

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\E}{\mathbb{E}}                       
\renewcommand{\P}{\mathbb{P}}                     

\newcommand{\eps}{\varepsilon}

\newcommand{\defeq}{\coloneqq}                    

\DeclareMathOperator{\Var}{Var}

\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}

\DeclarePairedDelimiter{\ceil}{\lceil}{\rceil}
\DeclarePairedDelimiter{\floor}{\lfloor}{\rfloor}
\DeclarePairedDelimiterX{\inner}[2]{\langle}{\rangle}{#1,#2}   

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\usepackage{thm-restate}  
\usepackage[capitalise,nameinlink,noabbrev,sort&compress]{cleveref}  
\crefname{theorem}{Theorem}{Theorems}          \Crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}                \Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}   \Crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{Conjecture}{Conjectures} \Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{fact}{Fact}{Facts}                   \Crefname{fact}{Fact}{Facts}
\crefname{definition}{Definition}{Definitions} \Crefname{definition}{Definition}{Definitions}
\crefname{assumption}{Assumption}{Assumptions} \Crefname{assumption}{Assumption}{Assumptions}
\crefname{example}{Example}{Examples}          \Crefname{example}{Example}{Examples}
\crefname{problem}{Problem}{Problems}          \Crefname{problem}{Problem}{Problems}
\crefname{remark}{Remark}{Remarks}             \Crefname{remark}{Remark}{Remarks}
\crefname{claim}{Claim}{Claims}                \Crefname{claim}{Claim}{Claims}
\crefname{algorithm}{Algorithm}{Algorithms}    \Crefname{algorithm}{Algorithm}{Algorithms}

\title{\vspace{-3.5em}Optimal Sub-Gaussian Mean Estimation in $\mathbb{R}$, Revisited\\[0.3em]\large How the Chernoff Method Finds the Lee--Valiant Estimator}
\author{Xiaoyu Li}
\affil{\href{mailto:xiaoyulics@gmail.com}{\texttt{xiaoyulics@gmail.com}}}   
\date{}                                     

\hypersetup{pdfauthor={Xiaoyu Li}, pdftitle={Optimal Sub-Gaussian Mean Estimation in R, Revisited: How the Chernoff Method Finds the Lee-Valiant Estimator}}

\begin{document}
\maketitle
\vspace{-2\baselineskip}

\begin{abstract}
Lee and Valiant constructed an estimator of the mean of a real distribution with finite variance
$\sigma^2$ that errs by at most $\sigma(1+o(1))\sqrt{2\log(1/\delta)/n}$ with probability $1-\delta$,
without knowing $\sigma$; this is optimal even for Gaussian data. We show how the Chernoff method finds
this estimator. A count of rare events is lopsided: to first order, its range at the level $\delta$ is
centred $\frac13\log(1/\delta)$ above its mean, and skewed data shift the range of the sample mean for the
same reason. The cure is to move $\frac13\log(1/\delta)$ samples' worth of mass to a central point, in
proportion to squared distance and at most one whole sample each; this is the estimator, and it needs no
estimate of $\sigma$. Its implicit estimate of $\sigma^2$ is often wrong, but its correction depends only
on where the variance sits. We then sketch the proof: a price for each discard makes the samples
independent again, one sample (the pivot) does not care about the scale, and convexity gives the key
inequality. The sketched argument also gives the sharper rate
$O(\log\log\frac1\delta/\log\frac1\delta+\log\frac1\delta/n)$ for the $o(1)$ term. It uses only
elementary calculus and probability.

\end{abstract}

\section{Introduction}\label{sec:intro}

Let $X_1,\dots,X_n$ be i.i.d.\ with mean $\mu$ and finite variance $\sigma^2$. Fix $\delta\in(0,1)$ and
write $L\defeq\log(1/\delta)$. We want an estimator $\hat\mu$ with
\begin{equation}\label{eq:goal}
  \P\bigl(\abs{\hat\mu-\mu}>(1+o(1))\,\sigma\sqrt{2L/n}\bigr)\le\delta ,
\end{equation}
without knowing $\sigma$. For Gaussian data the sample mean achieves \eqref{eq:goal}, and nothing does
better (\cref{sec:remarks}). Under finite variance alone, median-of-means
\citep{NemirovskyYudin1983,JerrumValiantVazirani1986,AlonMatiasSzegedy1999} achieves \eqref{eq:goal} up
to a constant factor, and \citet{Catoni2012} achieves the constant when $\sigma$ is known
\citep[see][]{LugosiMendelson2019}. \citet{LeeValiant2021} achieve it without knowing $\sigma$. Their
estimator moves a fraction of each sample to a median-of-means centre, proportional to its squared
distance from the centre and capped at $1$, so that $\frac L3$ samples' worth is moved in total, and then
averages.

\paragraph{What this paper does.} We derive that estimator instead of assuming it. \Cref{sec:pictures}
tells the story with concrete numbers. At the level $\delta$, a count of rare events is lopsided, and
skewed data shift the range of the sample mean by the same mechanism. The cure is to move $\frac L3$
samples' worth of mass to the centre, from where the variance is. The estimator's implicit estimate of
$\sigma^2$ is often wrong, but its correction does not care.
\Cref{fig:big} puts the whole argument on one page.
\Cref{sec:chernoff,sec:price,sec:uniform} turn this story into a proof, with the Chernoff method as the
only tool. We give the main steps in full and sketch the routine estimates. The prerequisites are first
courses in calculus and probability (\cref{sec:toolbox}).

\begin{theorem}[\citealp{LeeValiant2021}, with a sharper rate]\label{thm:main}
Let $\hat\mu$ be the estimator of \cref{def:est}. There are absolute constants $C,c_0>0$ such that, if
$\delta\le c_0$ and $L/n\le c_0$, then for every distribution with finite variance $\sigma^2$
\[
  \P\Bigl(\abs{\hat\mu-\mu}>(1+\eta)\,\sigma\sqrt{2L/n}\Bigr)\le\delta,
  \qquad\eta\defeq C\Bigl(\frac{\log L}L+\frac Ln\Bigr).
\]
\end{theorem}

The original analysis occupies about nine pages and yields $\eta=O(\log L/L+\sqrt{L/n})$; it uses a mesh
over the scale with Lipschitz interpolation and a four-variable inequality proved by case analysis. The
$L/n$ term is optimal in order (\cref{sec:remarks}); the constant $C$ is large, so the improvement is
asymptotic.

\section{What we use}\label{sec:toolbox}

Besides first-course calculus, we use the following facts.
\begin{enumerate}[label=(T\arabic*), leftmargin=*, itemsep=3pt]
\item \emph{Markov's and Chebyshev's inequalities}: for $a>0$,
\[
  \P(Y\ge a)\le\frac{\E Y}a\quad\text{if }Y\ge0,\qquad
  \P\bigl(\abs{Y-\E Y}\ge a\bigr)\le\frac{\Var Y}{a^2};
\]
the second is the first applied to $(Y-\E Y)^2$.
\item \emph{The Chernoff method}: for $S=Y_1+\dots+Y_n$ with independent $Y_i$ and every \emph{tilt}
$\theta>0$,
\[
  \P(S\ge a)\le e^{-\theta a}\prod_{i=1}^n\E e^{\theta Y_i},
\]
by (T1) applied to $e^{\theta S}$. For a standard Gaussian $Z$, $\E e^{\theta Z}=e^{\theta^2/2}$.
\item \emph{Convexity of $e^x$}: for all $a,b,x\in\R$ and $m\in[0,1]$,
\[
  1+a\le e^a,\qquad e^{(1-m)a+mb}\le(1-m)e^a+me^b,\qquad e^x\ge1+x+\tfrac12x^2+\tfrac16x^3 .
\]
\item \emph{Taylor expansions} near $0$:
\[
  e^u=1+u+\tfrac12u^2+\tfrac16u^3+O(u^4),\qquad\log(1+u)=u-\tfrac12u^2+\tfrac13u^3-\tfrac14u^4+O(u^5).
\]
For instance, $h(1+x)=\frac12x^2-\frac16x^3+O(x^4)$ for the $h$ of (T5); and if $Y$ has mean $0$, variance
$\sigma^2$ and third moment $m_3$ (and $\E e^{\theta Y}$ is finite for small $\theta$), then
\[
  \log\E e^{\theta Y}=\tfrac12\sigma^2\theta^2+\tfrac16m_3\theta^3+O(\theta^4).
\]
\item \emph{Poisson counts}: counts of rare events are close to Poisson counts. For a Poisson count $N$
with mean $\Lambda$,
\[
  \P(N=k)=\frac{e^{-\Lambda}\Lambda^k}{k!},\qquad\E e^{\theta N}=e^{\Lambda(e^\theta-1)},\qquad
  \Bigl(\frac ke\Bigr)^k\le k!\le ek\Bigl(\frac ke\Bigr)^k
\]
(for the last, compare $\log k!$ with $\int_1^k\log x\,dx$). We write $h(r)\defeq r\log r-r+1$.
\item \emph{The union bound}: for any events $A_1,\dots,A_k$,
\[
  \P(A_1\cup\dots\cup A_k)\le\P(A_1)+\dots+\P(A_k).
\]
\end{enumerate}
We measure an event of probability $P$ by its \emph{cost} $-\log P/L$: cost $1$ means probability
$\delta=e^{-L}$, and factors polynomial in $L$ change costs only by $O(\log L/L)$.

\section{The idea in one picture}\label{sec:pictures}

\begin{figure}[p]
\centering
\input{figures/bigpic}
\caption{The whole argument on one page ($L=20$, so $\delta=e^{-20}$). The top three rows are the story of
\cref{sec:pictures} (the problem, the cure, the worry); the bottom row is the idea of the proof
(\cref{sec:price}). Grey: the naive answer (the symmetric
range, the sample mean); orange: the $\frac L3$ effect and the mass moved to the centre; blue: the
estimator. The pull in the second row is schematic; the other numbers are computed for the stated
examples.}\label{fig:big}
\end{figure}

This section is heuristic; \cref{sec:chernoff,sec:price,sec:uniform} do not depend on it. Think of
$L=20$, so that $\delta=e^{-20}\approx2\cdot10^{-9}$. For a random quantity $Y$, a \emph{$\delta$-range} is
the narrowest interval whose two tails both have probability at most $\delta$; the \emph{Chernoff
$\delta$-range} is where the Chernoff bound for the tail is still at least $\delta$. The goal
\eqref{eq:goal} asks for a $\delta$-range of $\hat\mu$ of the form $\mu\pm\sigma\lambda$, where
\[
  \lambda\defeq\sqrt{2L/n}.
\]
A range that sticks out on one side has too much probability on that side.

What matters at the level $\delta$ are the \emph{far} samples, at positions $t\defeq\lambda(x-\mu)/\sigma$
of order $1$. By Chebyshev's inequality there are on average at most $2L$ of them, but each moves the
sample mean by $\frac t{2L}\sigma\lambda$, a visible fraction of the allowed error. So what matters is how
many fall in each far region: Poisson counts (T5).

\paragraph{The problem: to first order, the $\delta$-range of a count is centred $\frac L3$ above its mean.}
Take a Poisson count $N$ with mean $\Lambda=100$. The symmetric Chernoff range $100\pm\sqrt{2L\Lambda}$,
that is $[37,163]$, is lopsided:
\[
  \P(N\ge163)\approx2.3\,\delta,\qquad\text{while}\qquad\P(N\le37)\approx\delta/5000.
\]
The count's Chernoff range is $[43.9,169.6]$, with equal tails; it sits $6.7=\frac L3$ higher
(\cref{fig:big}, top row). (The exact range, $[47,164]$, is shifted a little less; the difference is of lower
order.) The reason is a fact about cubes. The Chernoff bound (T2) with the tilt $\log r$ gives
\[
  \P(N\ge r\Lambda)\le e^{-\Lambda h(r)},
\]
and (T5) shows that this is sharp up to a factor $ek$. With $N=\Lambda(1+x)$ and $b\defeq\sqrt{2L/\Lambda}$,
the log-tail
\[
  -\Lambda h(1+x)\approx\Lambda\bigl(-\tfrac12x^2+\tfrac16x^3\bigr)
\]
is a parabola plus a cube, and we read it only where it equals $-L$, near $x=\pm b$. There the cube is a
straight line, since
\[
  x^3-b^2x=x(x-b)(x+b)
\]
vanishes at $\pm b$; and a parabola plus a line is the same parabola, moved:
\[
  -\tfrac12x^2+\tfrac16b^2x=-\tfrac12\bigl(x-\tfrac16b^2\bigr)^2+\text{const}.
\]
So the range moves by $\frac16b^2$, that is by $\Lambda b^2/6=\frac L3$ counts, and keeps its width. The $\frac13$ is the $2$ of
$b^2=2L/\Lambda$ over the $3!$ of the cube.

The sample mean is a sum too. If the data have variance $\sigma^2$ and third central moment $m_3$, then by
(T2) and (T4) its log-tail at the deviation $\sigma x$ is
\[
  -n\bigl(\tfrac12x^2-\tfrac16\gamma_3x^3\bigr),\qquad\gamma_3\defeq m_3/\sigma^3,
\]
again a parabola plus a cube. So its Chernoff range moves by
\[
  \Delta=\frac L{3n}\cdot\frac{m_3}{\sigma^2}
\]
and keeps its Gaussian width (for exponential data with $n=1000$: $0.013\sigma$, against an exact
$0.011\sigma$). The cure is to subtract $\Delta$.

\paragraph{The cure: move $\frac L3$ samples' worth of mass to the centre, from where the variance is.}
The ratio
\[
  \frac{m_3}{\sigma^2}=\frac{\E\bigl[(X-\mu)\cdot(X-\mu)^2\bigr]}{\E\bigl[(X-\mu)^2\bigr]}
\]
is the average position of the data when each point is weighted by its squared distance: the
\emph{centre of mass of the variance}. (If far
points sit at the distances $1$ and $3$ in equal numbers, their plain average is $2$, but the centre of
mass of their variance is $2.8$.) Moving a fraction $w$ of a sample at $\kappa+d$ to $\kappa$ lowers the
average by $wd/n$. So $\Delta$ is exactly the effect of moving $\frac L3$ samples' worth of mass to the
centre, taken from each sample in proportion to its squared distance: with $d_i\defeq X_i-\kappa$ and
$w_i=\alpha d_i^2$, $\sum_iw_i=\frac L3$,
\[
  \kappa+\frac1n\sum_id_i(1-w_i)=\bar X-\frac L{3n}\cdot\frac{\sum_id_i^3}{\sum_id_i^2}.
\]
No scale has to be supplied: the number $\frac L3$ fixes $\alpha$. But a far sample can get $w_i>1$, and one
wild sample would make the correction unbounded. So we cap: drain the samples, as glasses of capacity
$1$, at speeds proportional to $d_i^2$ until $\frac L3$ has been drained (\cref{fig:big}, second row). This gives
\[
  \hat\mu=\kappa+\frac1n\sum_i(X_i-\kappa)(1-M_i),\qquad M_i=\min\{\alpha(X_i-\kappa)^2,1\},\qquad
  \sum_iM_i=\frac L3 ,
\]
the estimator of \citet{LeeValiant2021}. The centre only needs to be roughly right, and median-of-means
gives such a centre.

\paragraph{The worry: the scale is often wrong, but the correction is right.} The final $\alpha$ defines a
scale $\hat v\defeq L/(3n\alpha)$, the estimator's stand-in for $\sigma^2$. Take the \emph{spike law} with
$n=10^4$: each sample is, with probability $p=L/n$, a spike $a\approx22\sigma$ above $\mu$, and otherwise
slightly below $\mu$. The number $N$ of spikes is close to Poisson with mean $20$, and $\hat v\approx
\sigma^2N/L$; in one run out of a hundred, $N\le10$ and $\hat v$ is off by a factor of $2$. But each spike
gives the fraction $\frac L{3N}$, so the estimator always moves $\frac L3\approx6.7$ spikes' worth: $N$
cancels. Each spike moves $\bar X$ by $0.0022\sigma$, and the allowed error is $28$ spikes' worth above the
typical $20$. So the sample mean fails once $N\ge49$ (probability $15\delta$), and the estimator only once
$N\ge55$ (probability $\delta/23$; \cref{fig:big}, third row).

\section{From the Chernoff method to the estimator}\label{sec:chernoff}

We first take $\sigma$ known and, by shifting and scaling, $\mu=0$ and $\sigma=1$.

\paragraph{What Chernoff asks of a sample.} For Gaussian data, (T2) with the tilt $n\theta$ gives
\[
  \P(\bar X\ge\eps)\le e^{-n\theta\eps+n\theta^2/2};
\]
the best tilt is $\theta=\eps$, and the bound equals $\delta$ at $\eps=\lambda=\sqrt{2L/n}$. We measure a sample by $t\defeq\lambda(x-\kappa)$ from a centre
$\kappa$ near $\mu$, and look for an estimator
\begin{equation}\label{eq:onestep}
  \hat\mu=\kappa+\frac1{n\lambda}\sum_{i=1}^n\psi(t_i),\qquad t_i=\lambda(X_i-\kappa),
\end{equation}
with $\psi(t)\approx t$ near $0$ ($\psi(t)=t$ is the sample mean). For the target $\eps\defeq(1+\eta)\lambda$,
(T2) with the tilt $1$ gives
\[
  \P(\hat\mu\ge\eps)\le e^{-2L(1+\eta)}\bigl(\E e^{\lambda\kappa+\psi(t)}\bigr)^n,
\]
so (at $\kappa=0$) we need
\[
  \E e^{\psi(t)}\le e^{\lambda^2/2}\qquad\text{for every law with }\E t=0,\ \E t^2=\lambda^2.
\]
All we know about the law of $t$ is these two moments, so the natural way to bound $\E e^{\psi(t)}$ is a
parabola above $e^\psi$. As $\lambda\to0$ the mass of $t$ sits near $0$, so the parabola must touch $e^\psi$
at $0$, with slope $1$, and the allowance $e^{\lambda^2/2}$ then permits the coefficient $\frac12$:
\begin{equation}\label{eq:star}
  e^{\psi(t)}\le q_1(t)\defeq1+t+\tfrac12t^2\qquad\text{for all }t\in\R .
\end{equation}
This cannot be weakened: if $e^{\psi}$ rises above $q_1$ at some point, a law with a small mass there
breaks the bound as $\lambda\to0$. So \eqref{eq:star} says that every sample does at least as well as a
Gaussian sample, in the Chernoff sense. The bound is insensitive to the centre:

\begin{lemma}\label{lem:catoni}
Let $X$ have mean $0$ and variance $1$, let $c\in\R$, and let $\tau\defeq\lambda(X-c)$. If
$e^{\phi(\tau)}\le1+s\tau+K\tau^2$ for all $\tau$, then
\[
  \E e^{s\lambda c+\phi(\tau)}\le e^{K\lambda^2(1+c^2)}.
\]
\end{lemma}

\begin{proof}
$\E\tau=-\lambda c$ and $\E\tau^2=\lambda^2(1+c^2)$, so the left side is at most
\[
  e^{s\lambda c}\bigl(1-s\lambda c+K\lambda^2(1+c^2)\bigr)\le e^{K\lambda^2(1+c^2)},
\]
by $1+a\le e^a$.
\end{proof}

\paragraph{The two tails force a cubic.} The upper tail needs $\psi\le A\defeq\log q_1$; the lower tail,
the same for $-X$, needs $\psi\ge B$ with $B(t)\defeq-\log q_1(-t)$. Since
\[
  q_1(t)\,q_1(-t)=1+\tfrac14t^4,
\]
the band $B\le\psi\le A$ has width $\log(1+\frac14t^4)=O(t^4)$, and its edges expand as
\[
  A(t)=t-\tfrac16t^3+\tfrac18t^4+O(t^5),\qquad B(t)=t-\tfrac16t^3-\tfrac18t^4+O(t^5).
\]
So every one-step estimator that meets both requirements has
\begin{equation}\label{eq:cubic}
  \psi(t)=t-\tfrac16t^3+O(t^4).
\end{equation}
The sample mean violates this at third order. (It really fails under finite variance: one rare sample far
away moves $\bar X$ by much more than $\lambda$ with probability much larger than $\delta$.) In the original
units, $\psi(t)=t-t^3/6$ gives
\[
  \hat\mu=\bar X-\frac L{3n}\,\hat m_3,
\]
with $\hat m_3$ the empirical third moment about $\kappa$: exactly the shift $\Delta$ of
\cref{sec:pictures}.

\paragraph{Cutting the cubic off is discarding.} The cubic explodes for large $\abs t$, while $A$ grows
only like $2\log\abs t$, so it must be cut off. We keep a weighted mean, $\psi(t)=t(1-M(t))$ with
$0\le M\le1$, and take the simplest weight, which drops a sample completely where the cubic returns to
zero:
\[
  M(t)\defeq\min\{t^2/6,1\}.
\]
We call $M(t)$ the \emph{discarded fraction} of a sample at $t$.

\begin{lemma}\label{lem:s1}
For all $t\in\R$,
\[
  e^{t(1-M(t))}\le1+t+\tfrac12t^2 .
\]
\end{lemma}

\begin{proof}
For $\abs t\ge\sqrt6$ the left side is $1\le q_1(t)$. For $\abs t<\sqrt6$, read $M=t^2/6$ as the
probability of discarding: by convexity (T3), $e^{(1-M)t}\le(1-M)e^t+M$, so it suffices that
\[
  f(t)\defeq e^{-t}q_1(t)+\tfrac16t^2-1-\tfrac16t^2e^{-t}\ge0.
\]
Now $f(0)=0$ and $f'(t)=\frac13t\bigl(1-(1+t)e^{-t}\bigr)$ has the sign of $t$, since $e^t\ge1+t$.
\end{proof}

With \cref{lem:catoni} ($s=1$, $K=\frac12$), this settles known variance: for a fixed centre $c$, the
estimator \eqref{eq:onestep} with $\psi(t)=t(1-M(t))$ satisfies
\[
  \P\bigl(\hat\mu-\mu\ge(1+\eta)\sigma\lambda\bigr)\le\delta e^{-L(2\eta-c^2)},
\]
where $c$ is the error of the centre in units of $\sigma$. So a crude centre suffices.

\paragraph{Unknown variance: count the discards.} Without $\sigma$ we replace $\sigma^2$ by a scale $v$,
\[
  M_v(t)\defeq\min\{t^2/(6v),1\}\quad(v>0),\qquad M_0(t)\defeq\mathbf 1\{t\ne0\},
\]
and choose $v$ so that the total discarded mass is $\frac L3$. \Cref{sec:pictures} gives the reason: without the
cap this is exactly the shift $\Delta$, with $\sigma^2$ estimated from the same sample. (At the true scale
the expected discarded mass is also at most $\frac L3$, and about $\frac L3$ for light tails.) Unlike an
empirical variance, the discarded mass moves by at most $1$ per sample, which makes it robust; the
equation is Huber's ``Proposal~2'' \citep{Huber1964}.

\begin{definition}[the estimator]\label{def:est}
Let $\kappa$ be the median of the means of $\ceil L$ blocks of $\floor{n/\ceil L}$ consecutive samples,
$t_i\defeq\lambda(X_i-\kappa)$, and $\hat v\ge0$ the largest $v$ with
\begin{equation}\label{eq:budget}
  \sum_{i=1}^nM_v(t_i)=\tfrac L3
\end{equation}
($\hat v\defeq0$ if there is none). Output
\[
  \hat\mu\defeq\kappa+\frac1n\sum_{i=1}^n(X_i-\kappa)\bigl(1-M_{\hat v}(t_i)\bigr).
\]
\end{definition}

With $\alpha=L/(3n\hat v)$ this is the estimator of \cref{sec:pictures} and of \citet{LeeValiant2021}. It commutes
with affine maps and is odd, so from now on $\mu=0$ and $\sigma=1$, and
\begin{equation}\label{eq:units}
  n\lambda\hat\mu=\sum_i\bigl(\lambda X_i-t_iM_{\hat v}(t_i)\bigr),\qquad
  \sum_iM_{\hat v}(t_i)\le\tfrac L3,\ \text{with equality if }\hat v>0.
\end{equation}

\section{Why a wrong scale costs nothing}\label{sec:price}

\paragraph{The calibrated scale is not accurate.} For the spike law of \cref{sec:pictures}, $\hat v\approx N/L$ with
$N$ nearly Poisson with mean $L$, so $\P(\hat v\le\frac12)\approx e^{-h(1/2)L}=e^{-0.15L}$, far larger
than $\delta$. At a wrong scale $v$ the estimator uses $t-t^3/(6v)$ near $0$, which violates
\eqref{eq:cubic}. So the analysis must work at a wrong scale, and it needs more freedom.

\paragraph{A price for each discard.} The budget $\sum_iM_{\hat v}(t_i)=\frac L3$ ties the samples
together: more discards at one sample mean fewer at the others, while the Chernoff method needs
independent terms. The cure is to let each sample pay for its own discards. Since the total is fixed, we
may add $\pi(\sum_iM_{\hat v}(t_i)-\frac L3)$, which is $0$, to the exponent with any \emph{price} $\pi$;
we also allow any tilt $s>0$. For $v\ge0$, $c\in\R$ and $\tau\defeq\lambda(x-c)$, the \emph{score} of a sample
is
\[
  \zeta_{v,c}(x)\defeq s\lambda x+g_v(\tau),\qquad g_v(\tau)\defeq(\pi-s\tau)M_v(\tau),
\]
that is,
\[
  \zeta_{v,c}(x)=s\lambda c+\bigl(1-M_v(\tau)\bigr)\,s\tau+M_v(\tau)\,\pi :
\]
the kept fraction counts at its tilted value, the discarded fraction at the price. By \eqref{eq:units}, since $n\lambda\eps=2L(1+\eta)$,
\begin{equation}\label{eq:event}
  \hat\mu\ge\eps\implies\sum_{i=1}^n\zeta_{\hat v,\kappa}(X_i)\ge2sL(1+\eta)+\tfrac\pi3L
  \qquad(\text{if }\hat v>0\text{ or }\pi\le0).
\end{equation}
At a fixed scale and centre the sum is a sum of independent terms.

\paragraph{The least price.} As in \cref{sec:chernoff} we ask for a pointwise bound, now with the
interpolation (a choice)
\[
  q_s(\tau)\defeq(1-s)+s\,q_1(\tau)=1+s\tau+\tfrac s2\tau^2 ,
\]
namely
\begin{equation}\label{eq:reqs}
  e^{s\tau+g_v(\tau)}\le q_s(\tau)\qquad\text{for all }\tau .
\end{equation}
Then \cref{lem:catoni} and Markov's inequality bound the probability in \eqref{eq:event} by
\[
  \exp\Bigl(-L-2s\eta L+sc^2L+\bigl[(1-s)-\tfrac\pi3\bigr]L\Bigr).
\]
To get $\delta$ at every
tilt the bracket must be $\le0$ (\emph{Markov's condition} $\pi\ge3(1-s)$), and a larger price only makes
the pointwise bound harder. So we take the least price
\begin{equation}\label{eq:price}
  \pi=3(1-s),
\end{equation}
positive for $s<1$ and negative for $s>1$.

\paragraph{Every scale passes through one pivot.} The score is a weighted average of the \emph{kept line}
$s\tau$ and the \emph{discarded level} $\pi$; the scale only sets the weight $M=M_v(\tau)$. The two cross at
the \emph{break-even sample} $\tau^\ast\defeq\pi/s$, where the score is $\pi$ whatever the scale: every scale
passes through the \emph{pivot} $(\tau^\ast,\pi)$ (\cref{fig:big}, bottom row, for $s=\frac12$). Left of it, discarding counts more than
keeping, so a scale that is too small (discards too much) breaks the bound there; right of it, a scale
that is too large does.

\paragraph{The key inequality.} For each tilt there is a scale at which the bound holds. The proof repeats
that of \cref{lem:s1}, with the price in place of $0$: read the discarded fraction as the probability of a
coin flip between the exponents $s\tau$ and $\pi$, and use convexity.

\begin{lemma}[key inequality]\label{lem:key}
Let $s\in(0,\frac32]$, $\pi=3(1-s)$ and $v_s\defeq e^\pi/s$. Then
\[
  e^{s\tau+g_{v_s}(\tau)}\le q_s(\tau)\qquad\text{for all }\tau\in\R .
\]
\end{lemma}

\begin{proof}
Let $M\defeq M_{v_s}(\tau)$, $\omega\defeq1/(6v_s)$, and $F(m)\defeq(1-m)e^{s\tau}+me^\pi$. By convexity,
$e^{(1-M)s\tau+M\pi}\le F(M)$. \emph{Step 1: $F(\omega\tau^2)\le q_s(\tau)$.} Multiplying by $e^{-s\tau}$
and using $\omega e^\pi=\frac s6$, this says $f\ge0$ for
\[
  f(\tau)\defeq e^{-s\tau}q_s(\tau)+\omega\tau^2-1-\tfrac s6\tau^2e^{-s\tau}.
\]
Now $f(0)=0$ and
\[
  f'(\tau)=\tau\bigl(2\omega-\tfrac s3\,y\,e^{-s\tau}\bigr),\qquad y\defeq s\tau+3s-2;
\]
as $e^{-s\tau}=e^{3s-2}e^{-y}$ and $ye^{-y}\le e^{-1}$, the bracket is at least $2\omega-\frac s3e^{3s-3}=0$. So $f'$ has the sign of $\tau$.
\emph{Step 2.} $F$ is linear in $m$, increasing for $\tau<\tau^\ast$ and nonincreasing for
$\tau\ge\tau^\ast$. For $\tau<\tau^\ast$, $M\le\omega\tau^2$ gives $F(M)\le F(\omega\tau^2)$. For
$\tau\ge\tau^\ast$, either $M=\omega\tau^2$, or $M=1$ and $F(1)=e^\pi\le q_s(\tau^\ast)\le q_s(\tau)$: at $\tau^\ast$ we have
$F\equiv e^\pi$, so Step~1 at $\tau^\ast$ gives the first inequality, since $q_s$ increases on $[-1,\infty)\ni\tau^\ast$ when $s\le\frac32$.
\end{proof}

The scale $v_s=e^{3(1-s)}/s$ decreases from $\infty$ through $v_1=1$ to $v_{3/2}\approx0.149$, so every
calibrated scale $\hat v\ge v_{3/2}$ equals $v_s$ for exactly one tilt: an overestimated scale is met with
$s<1$ and a positive price, an underestimated one with $s>1$ and a negative price. With
\cref{lem:catoni}, for every fixed centre $c$,
\begin{equation}\label{eq:mgf}
  \P\Bigl(\sum_i\zeta_{v_s,c}(X_i)\ge2sL(1+\eta)+\tfrac\pi3L\Bigr)\le\delta e^{-s(2\eta-c^2)L}.
\end{equation}
\emph{Every scale costs $\delta$}: a wrong scale only changes the tilt, which only multiplies $\eta$. In the
spike example, $\hat v\approx2.75$ is met with $s\approx0.76$, $\pi\approx0.73$, and $\hat v\approx0.5$ with
$s\approx1.18$, $\pi\approx-0.53$; the pivot is the rigorous form of ``the correction does not care
about~$N$''.

\paragraph{Why the budget must be $\frac L3$.} With a budget $\beta\frac L3$, Markov's condition becomes
\[
  \pi\ge\frac{3(1-s)}\beta :
\]
in the $(s,\pi)$ plane, the region above a line through $(1,0)$ of slope $-3/\beta$. The requirement at
the pivot,
\[
  e^\pi\le q_s(\tau^\ast)=1+\pi+\frac{\pi^2}{2s},
\]
does not involve the scale, and puts $(s,\pi)$ below a curve through $(1,0)$ of slope $-3$. Tilts on both sides of $1$ are needed (below $1$
for overestimated scales, above $1$ for underestimated ones), and both survive only if the line is the
tangent: $\beta=1$, and $\pi=3(1-s)$ is the tangent line. So within this scheme the number of discards
$\frac L3$ is forced, and it is the number that the cure in \cref{sec:pictures} chose.

\section{Proof of \texorpdfstring{Theorem~\ref*{thm:main}}{Theorem 1.1}, in outline}\label{sec:uniform}

The bound \eqref{eq:mgf} holds at a fixed scale and centre, while the estimator chooses both from the data.
We cover the possible values by a grid of cells and take a union bound. We sketch the routine estimates;
all constants can be made explicit (the proof gives $C\approx2.6\cdot10^4$). By oddness it suffices to bound
$\P(\hat\mu\ge\eps)$ for laws with mean $0$ and variance $1$.

\paragraph{The centre.} Each block mean has variance at most $4L/n$, so by Chebyshev's inequality it
exceeds $r\defeq4e^2\sqrt{L/n}$ with probability at most $1/(4e^4)$. The median exceeds $r$ only if half of
the $\ceil L$ independent blocks do, and a union bound over the sets of blocks gives
$\P(\abs\kappa>r)\le2\delta^2$.

\paragraph{Large scales.} A very large $\hat v$ would need a tilt near $0$, where \eqref{eq:mgf} is weak.
But then $\frac L3$ units are discarded at a large scale, which needs many far samples; a Chernoff bound on
the discarded mass shows that $\hat v>V$, for a suitable constant $V$, has probability at most
$\delta^{1.2}$.

\paragraph{One cell.} Fix a grid scale $v=v_s$ and a grid centre $\bar c$, and suppose that
\[
  \hat v\in\bigl(v/(1+\nu),\,v\bigr]\qquad\text{and}\qquad\abs{\kappa-\bar c}\le\rho\defeq\frac{\nu L}{n\lambda}.
\] Replacing $(\hat v,\kappa)$ by
$(v,\bar c)$ changes the sum of scores by at most $2G\nu L$ with $G=8$. Moving the scale changes each
discarded fraction by at most the factor $1+\nu$, and the budget $\sum_iM_{\hat v}(t_i)\le\frac L3$ caps the
total change; moving the centre changes each score by at most $G\lambda\rho$, because $\abs{g_v'}\le G$. So
\eqref{eq:event} and \eqref{eq:mgf} bound the probability of the cell by
\[
  \delta\exp\bigl(-s(2\eta-\bar c^2)L+2G\nu L\bigr).
\] Scales below $v_{3/2}$ are handled by the tilt $s=\frac32$, whose
price is negative, so that extra discards only lower the score.

\paragraph{Summing over the cells.} The scales from $v_{3/2}$ to $V$ with ratio $1+\nu$, and the centres in
$[-r,r]$ with spacing $2\rho$, give $O(1/\nu^2)$ cells. With $\nu=\eta/320$ and $s\ge\frac1{10}$, each cell
costs $\delta e^{-\Omega(\eta L)}$ as soon as $\eta\ge O(r^2)=O(L/n)$, the price of the centre's error. The
$O(1/\eta^2)$ cells then cost at most $\delta/4$ once $e^{-\Omega(\eta L)}\ll\eta^2$, that is, once
$\eta\ge C\log L/L$, the price of the grid. Adding the two tails and the centre's failure probability
gives \cref{thm:main}, with
\[
  \eta=C\Bigl(\frac{\log L}L+\frac Ln\Bigr).
\]

\section{Remarks}\label{sec:remarks}

\paragraph{What is forced and what is chosen.} \Cref{tab:numbers} lists the ingredients of the estimator and
of the proof.

\begin{table}[h]
\centering\small
\begin{tabular}{@{}llp{8.2cm}@{}}
\toprule
Ingredient & Status & Reason\\
\midrule
scale $\lambda=\sqrt{2L/n}$ & forced & optimal Chernoff tilt for Gaussian data\\
requirement \eqref{eq:star} & forced as $\eta\to0$ & laws with one small far atom\\
cubic $t-t^3/6$ & forced near $0$ & the two tails: $q_1(t)\,q_1(-t)=1+\frac14t^4$\\
cut-off $\min\{t^2/6,1\}$ & chosen & simplest weight; a sample gives at most all of itself\\
budget $\frac L3$ & forced in the scheme & the shift $\Delta$ read as a mass; the tangent (\cref{sec:price})\\
price $3(1-s)$ & least admissible & Markov's condition\\
$q_s$ and $v_s$ & chosen & interpolation; Step~1 of \cref{lem:key} is then exact\\
$\log L/L$ in $\eta$ & from the proof & union bound over $\mathrm{poly}(1/\eta)$ cells\\
$L/n$ in $\eta$ & optimal order & error of the centre; matched by the lower bound below\\
\bottomrule
\end{tabular}
\caption{The ingredients of the estimator and of the proof.}\label{tab:numbers}
\end{table}

\paragraph{Sharpness.} An estimator that errs by less than $m$ under the two $\pm1$-valued laws with means
$\pm m$ gives a test between them, and the best test errs with probability about $(1-m^2)^{n/2}$, up to a
factor polynomial in $L$. Since these laws have variance $1-m^2$, any guarantee of the form of
\cref{thm:main} needs
\[
  \eta\ge\frac L{2n}\Bigl(1-O\Bigl(\frac Ln\Bigr)\Bigr)-O\Bigl(\frac{\log L}L\Bigr).
\] The same argument with the
Gaussian laws $N(\pm m,1)$ shows that the constant $\sqrt2$ cannot be beaten even for Gaussian data. We do
not know whether the $\log L/L$ term is needed.

\paragraph{Relation to the original proof.} Lemma~7 of \citet{LeeValiant2021}, rewritten in our notation,
uses the same tilts and prices, paired with the scale $(2-s)/s^2$; we pair them with $e^{3(1-s)}/s$, which is
what lets the coin-flip proof replace their case analysis. (Their Eq.~(11) evaluates the endpoint $y=-1$
with the expression for $y=+1$; with their pairing the requirement still holds for $s\in[0.1,1.5]$, as we
checked numerically.) A different, convex location--scale estimator with the same guarantee is analysed by
\citet{Rubtsov2026}. We checked the identities in this paper with computer algebra, and the inequalities
numerically.

\section*{Methodology statement}

This paper was produced with Claude (Anthropic's Claude Opus~5.5 model, used through Claude Code). Under
the author's direction, the model searched the literature and checked each citation against its source;
drafted the derivation, the proofs and the text; ran independent adversarial checks of the proofs with
fresh model instances; carried out the numerical and symbolic checks (Python with NumPy, SciPy and SymPy);
and drew the figure in TikZ. The author chose the problem, directed the presentation through many rounds
of revision, and has checked and understood all parts of the paper. The proof of \cref{thm:main} is given
in outline in \cref{sec:uniform}.

{\small\setlength{\bibsep}{2pt plus 0.5pt}
\bibliographystyle{plainnat}   
\bibliography{refs_short}}

\end{document}